\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\title{Matching a richer stack lowers the risk of going out first:\\ the all-in conjecture of Angel and Holmes}
\author{Vamshi Jandhyala}
\date{30 November 2026\\[2pt] \small Preprint v1, \href{https://doi.org/10.5281/zenodo.24681382}{doi:10.5281/zenodo.24681382};
\texttt{github.com/jvvk/mathematics}, tag \texttt{all-in-matching-stacks-v1}}

\begin{document}
\maketitle

\begin{abstract}
Three players hold capital $x,y,z>0$. At each step two of them, chosen uniformly at random, stake the poorer one's
whole capital on a fair coin, so the poorer of the pair is either eliminated or doubles. Let $f(x,y,z)$ be the
probability that the first player is the first to be eliminated. Angel and Holmes conjectured that
$f(x,y,z)>f(y,y,z)$ whenever $x<y$: raising your stack to match a richer opponent's lowers your chance of going out
first, even though $f$ is not monotone in $x$. We prove the conjecture. With $y=1$, the cases $z\le2^{-14}$ and $z\ge32$
follow from an auxiliary game against an immortal opponent, whose first-elimination probability is monotone with a
quantified jump at equal stacks. The middle range $2^{-14}<z<32$ is settled by an exact computer certificate: a
partition of the $(x,z)$ rectangle into $70{,}373$ convex cells, on each of which a truncated recursion with a proved
tail bound shows the difference is positive. An independent program confirms the partition and every margin.
\end{abstract}

\section{A question to try first}

Three players start with $1$, $2$ and $1$ chips. Each round two of them are picked at random and toss a fair coin for
the poorer one's whole stack (if their stacks are equal, for that common amount). Player~1 holds the smallest stack.
Would player~1 rather have $2$ chips, matching player~2? Stop and guess before reading on.

Exact computation gives $f(1,2,1)=3/7$ and $f(2,2,1)=2/7$, where $f$ is the probability of being the first player
eliminated. Matching the richer opponent helps a lot here. The surprise is that more money does not always help:
Angel and Holmes showed that $f$ is not decreasing in a player's own stack \cite{HH}. What they conjectured is the
special statement that matching never hurts.

\begin{theorem}[Angel and Holmes's conjecture \cite{HH}, Conjecture 9]\label{thm:main}
For all $x,y,z>0$ with $x<y$, $f(x,y,z)>f(y,y,z)$.
\end{theorem}

He and Holmes proved, by a computer-assisted MILP method, that $f(x,y,z)>f(y,x,z)>f(z,x,y)$ for $0<x<y<z$ (ordering of
the first-elimination probabilities by stack), and reported that the same method became too slow for
Conjecture~9 \cite{HH}. The all-in rule appears among the variants of three-player gambler's ruin listed by Diaconis and
Ethier \cite{DE}, and Marfil \cite{M} computes exact placing probabilities for all-in games with integer stacks as
absorbing Markov chains; neither addresses this inequality. The game is scale invariant, so we fix $y=1$ throughout and write
\[
D(x,z)=f(x,1,z)-f(1,1,z),\qquad 0<x<1,\ z>0.
\]
The proof has three parts: two analytic theorems for small and large $z$ (Sections~\ref{sec:large} and
\ref{sec:small}), and an exact certificate for the bounded middle range (Section~\ref{sec:middle}). Two features make
the middle range delicate. First, $D$ does not tend to $0$ as $x\to1^-$: with $x<1$, if player~1 beats player~2 then
player~2 survives with the tiny stack $1-x$ and can still be knocked out by player~3, so $f$ jumps at $x=y$. Second, $f$
also jumps along every line where two stacks become equal after some doublings, such as $2^k(1-x)=z$, and these lines
accumulate.

\section{Two elementary bounds}

In any state, each chosen pair has at most one coin outcome that leaves both players alive, so each round eliminates
someone with probability at least $1/2$. Hence $\Pr(\text{no elimination in }n\text{ rounds})\le2^{-n}$ (the same
observation gives Marfil's bound of $2$ on the expected time to the first elimination \cite[Theorem~5]{M}). In any one
round at most two of the six equally likely directed outcomes eliminate a given player, so that player is eliminated
first with probability at most $\frac13\sum_{n\ge1}2^{-(n-1)}=\frac23$. Write $f_N$ for the probability that player~1
is eliminated first within $N$ rounds and $a_N$ for the probability that nobody is eliminated in $N$ rounds. Then
\begin{equation}\label{eq:tail}
f_N\le f\le f_N+\tfrac23 a_N\le f_N+\tfrac23 2^{-N}.
\end{equation}
The same holds for the auxiliary processes below.

\section{Two stacks against an immortal opponent}

Let two finite players with stacks $a,b$ play against a third, immortal player: a finite player who plays the
immortal one is eliminated or doubles with probability $1/2$ each, and the finite players play each other by the
all-in rule. Let $p(r)$, $r=a/b$, be the probability that the player with stack $a$ is eliminated first. By symmetry
$p(r)+p(1/r)=1$ and $p(1)=1/2$, and conditioning on the first round gives
\begin{equation}\label{eq:p}
6p(r)=\begin{cases}2+p(2r)+p(r/2)+p\!\left(\frac{2r}{1-r}\right),&r<1,\\[2pt]
2+p(2)+p(1/2),&r=1,\\[2pt] 1+p(2r)+p(r/2)+p\!\left(\frac{r-1}{2}\right),&r>1.\end{cases}
\end{equation}

\begin{lemma}\label{lem:p}
$p$ is nonincreasing with values in $[1/3,2/3]$, $p(0^+)=2/3$, and its jumps $h(r)=p(r^-)-p(r)$ satisfy
$h(1)\ge5/84$ and $h(1/2)\ge1/84$.
\end{lemma}

\begin{proof}
Iterate the operator \eqref{eq:p} from $p_0\equiv1/2$ (the value $1/2$ is assigned to games still alive after $n$
rounds). If $p_n$ is nonincreasing with values in $[1/3,2/3]$, then on $(0,1)$ and on $(1,\infty)$ all three arguments
in \eqref{eq:p} increase with $r$, so $p_{n+1}$ is nonincreasing on each interval; its values lie in $[1/2,2/3]$ on
$(0,1)$ and in $[1/3,1/2]$ on $(1,\infty)$, and $p_{n+1}(1)=1/2$, so $p_{n+1}$ is nonincreasing on $(0,\infty)$. By
\eqref{eq:tail}, $p_n\to p$ uniformly, so $p$ inherits both properties. Letting $r\to0^+$ in the first line of
\eqref{eq:p} gives $6L=2+3L$, so $p(0^+)=2/3$ and $p(\infty)=1/3$.

All argument maps in \eqref{eq:p} are strictly increasing, so subtracting the value equations at $r=1,\frac12,2$ from
their left limits gives
\[
6h(1)=\tfrac13+h(2)+h(\tfrac12),\quad 6h(\tfrac12)=h(1)+h(\tfrac14)+h(2),\quad 6h(2)=h(4)+h(1)+h(\tfrac12),
\]
where the $\frac13$ is $p(\infty)$, the limit of the branch $p(2r/(1-r))$ as $r\to1^-$, a branch absent at $r=1$. With
$w=h(1)$, $u=h(\frac12)$, $v=h(2)$ and all jumps nonnegative, $6u\ge w+v$ and $6v\ge w+u$, so $u,v\ge w/5$, and the
first equation gives $6w\ge\frac13+\frac25w$, that is $w\ge5/84$; then $u\ge1/84$.
\end{proof}

\section{A large third stack}\label{sec:large}

\begin{theorem}\label{thm:large}
If $0<x<1$ and $z\ge32$, then $D(x,z)\ge1/56$.
\end{theorem}

\begin{proof}
Couple the game from $(x,1,z)$ with the immortal-opponent process from $(x,1)$ by using the same pairs and coins. Before
round $j+1$, if nobody has been eliminated, the two finite stacks sum to at most $2^j+x$ (a finite-finite bet keeps the
sum; a win against the large player adds at most the current finite stack), so the large stack is at least
$z+1-2^j\ge33-2^j$, which exceeds both finite stacks for $j\le4$. So through five rounds the large player behaves
exactly as the immortal one, and the two processes have the same eliminations. By \eqref{eq:tail} applied to both,
$|f(x,1,z)-p(x)|\le\frac23 2^{-5}=\frac1{48}$, and likewise $|f(1,1,z)-p(1)|\le\frac1{48}$. By Lemma~\ref{lem:p},
$p(x)-p(1)\ge p(1^-)-\frac12=h(1)\ge\frac5{84}$, so $D(x,z)\ge\frac5{84}-\frac2{48}=\frac1{56}$.
\end{proof}

\section{A small third stack}\label{sec:small}

Now player~3 is small. Write $x=1-dz$ with $d>0$. The following \emph{boundary process} describes the game in the limit
of a tiny third stack. Measure the small stack in units of $z$; it starts at $c=1$, and the large gap $1-x$ is $d$ units.
Before the two large players meet, a loss by the small player ends the process with player~1 safe; a win doubles $c$
and moves the large gap by $\pm c$. After $k$ such wins the gap is $d+q$ with $q$ running once over the odd integers
$Q_k=\{-(2^k-1),\dots,2^k-1\}$ ($Q_0=\{0\}$). When the large players meet with gap $t$, the loser is eliminated or
becomes a small finite player facing the winner, who is then treated as immortal. Player~1's two meeting outcomes
contribute $H(t,c)/6$ in total, where $H(t,c)=p(-t/c)$ for $t<0$ and $H(t,c)=1$ for $t\ge0$ (at $t=0$ the tie rule
eliminates one of the two at once). So player~1's first-elimination probability in this process is
\begin{equation}\label{eq:F}
F(d)=\sum_{k\ge0}\frac1{6^{k+1}}\sum_{q\in Q_k}H(d+q,2^k).
\end{equation}

\begin{lemma}\label{lem:F}
$F(d)-F(0)\ge\frac1{3024}$ for every $d>0$, and $F(0)\le\frac{17}{72}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:p}, $H(t,c)$ is nondecreasing in $t$, so every term of \eqref{eq:F} is nondecreasing in $d$. The term
$k=1$, $q=-1$ increases by $p(\frac{1-d}2)-p(\frac12)\ge h(\frac12)\ge\frac1{84}$ if $0<d<1$, and by
$1-p(\frac12)\ge\frac13$ if $d\ge1$; its weight is $\frac1{36}$. At $d=0$, half of each $Q_k$ ($k\ge1$) is positive,
with $H=1$, and half negative, with $H\le\frac23$; so
$F(0)\le\frac16+\sum_{k\ge1}2^{k-1}\cdot\frac53\cdot6^{-k-1}=\frac{17}{72}$.
\end{proof}

\begin{lemma}\label{lem:couple}
If $0<z\le2^{-14}$ and $0\le d\le3$, then $|f(1-dz,1,z)-F(d)|\le\frac1{6144}$.
\end{lemma}

\begin{proof}
Couple the game and the boundary process by the same pairs and coins for $N=12$ rounds. Before the large players meet,
after $k\le N-1$ small wins the small stack is $2^kz\le\frac18$ while both large stacks exceed
$1-(3+2^{N-1})z\ge\frac78-\frac3{16384}$, so the comparisons and the gap $d+q$ are exact. After the meeting the two
now-small stacks sum to $U\le(3+2^{k+1})z$, and $U$ at most doubles per round while the large player is richer than
both; through the remaining rounds $U\le(3\cdot2^{N-1}+2^N)z\le\frac58$, so the large player keeps more than
$2-2z-\frac58>1$ and behaves exactly as an immortal one. Comparisons between small stacks, ties included, agree. So the
two processes have the same eliminations through $N$ rounds, and \eqref{eq:tail} applied to both gives
$|f-F(d)|\le\frac23 2^{-12}=\frac1{6144}$.
\end{proof}

\begin{theorem}\label{thm:small}
If $0<x<1$ and $0<z\le2^{-14}$, then $D(x,z)\ge\frac1{193536}$.
\end{theorem}

\begin{proof}
Let $d=(1-x)/z$. If $d\le3$, Lemmas~\ref{lem:F} and~\ref{lem:couple} (also at $d=0$) give
$D\ge\frac1{3024}-\frac2{6144}=\frac1{193536}$. If $d>3$, consider the outcome patterns ``$k$ wins by player~3 (against
either large player), then player~2 beats player~1'', $k=0,1,2$. During the prefix player~3 stays below
$4z<1-3z\le$ player~2's stack, and at the final meeting player~2 leads by at least $(1-x)-(2^k-1)z>0$, so each pattern
eliminates player~1 first: wins by player~3 can eliminate only player~1 (when player~1 is the poorer of that pair), and
otherwise the final meeting does. The patterns
are disjoint, with total probability $\sum_{k=0}^2 2^k6^{-k-1}=\frac{13}{54}$. With Lemma~\ref{lem:couple} at $d=0$,
$D\ge\frac{13}{54}-\frac{17}{72}-\frac1{6144}=\frac{247}{55296}$.
\end{proof}

\section{The middle range: an exact certificate}\label{sec:middle}

It remains to show $D>0$ on the open rectangle $\mathcal R=(0,1)\times(2^{-14},32)$. Every stack reached from
$(x,1,z)$ or $(1,1,z)$ after finitely many rounds is an affine form $c_0+c_1x+c_2z$ with integer coefficients, and the
transitions depend only on the signs of differences of such forms. On a relatively open convex polygon, segment or
point $C$ with rational vertices, the sign of an affine form is constant if its values at the vertices are all
positive, all negative or all zero, and this is decided exactly.

\begin{lemma}\label{lem:cell}
For a cell $C$ and depth $N$, let $\ell_N(C)$ be the probability that player~1 is eliminated first within $N$ rounds
from $(x,1,z)$, computed with each comparison taken at its sign on $C$ when that sign is constant and with the smallest of
the three cases $<,=,>$ otherwise; and let $u_N(C)$ be the analogous upper bound from $(1,1,z)$ with tail
$\frac23\cdot$(probability alive after $N$ rounds), taking the largest case at undecided comparisons. Then
$D(x,z)\ge\ell_N(C)-u_N(C)$ for every $(x,z)\in C$.
\end{lemma}

\begin{proof}
At a point of $C$ each comparison has one definite sign, and the recursion at that point is one of the branches over
which the minimum (respectively maximum) is taken; \eqref{eq:tail} bounds the tails.
\end{proof}

The certificate is a partition of $\mathcal R$ into cells with $\ell_N(C)-u_N(C)>0$. It is built by a worklist. The width of a cell
is the larger of its spans in $x$ and in $z$. A cell of width more than $2^{-8}$ is tried at depths $N=6,8,10,12,13$
and split at the first depth whose bound is not positive and which has an undecided comparison at a node of weight at
least $6^{-6}$; a cell of width at most $2^{-8}$ is tried at depths $N=8,10,12,13$ and split only if all four fail.
A split is exact, along the line of such a comparison, into its open negative part, its zero segment and its open
positive part. All arithmetic is in integers and rationals: probabilities at depth $N$ are integers in units of
$1/(3\cdot6^N)$, and signs are evaluated in $128$-bit integers with explicit size guards.

\begin{proposition}\label{prop:cert}
The procedure terminates with a partition of $\mathcal R$ into $70{,}373$ cells ($21{,}671$ polygons, $35{,}186$ open
segments, $13{,}516$ points), each with $\ell_N(C)-u_N(C)>0$. The smallest margin is $1/20{,}155{,}392$, on a segment
certified at depth $10$. Hence $D>0$ on $\mathcal R$.
\end{proposition}

Figure~\ref{fig:cells} shows the cells. Away from the diagonal a few large cells suffice; the cells crowd towards
$x=1$ for $2^{-7}\lesssim z\lesssim\frac12$, where the near-tie lines $2^k(1-x)=z$ accumulate and the gap is smallest.

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{cells.png}
\caption{The $21{,}671$ certified polygons of the middle range, coloured by the depth that certified them (segments and
points are not drawn). Left: the whole rectangle in $(x,\log_2z)$. Right: the corner near the diagonal $x=y$, where the
lines on which two stacks tie after a few doublings accumulate and most of the splitting happens.}
\label{fig:cells}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By scaling take $y=1$. Theorem~\ref{thm:small} covers $z\le2^{-14}$, Theorem~\ref{thm:large} covers $z\ge32$, and
Proposition~\ref{prop:cert} covers $2^{-14}<z<32$.
\end{proof}

\section*{Verification and AI use}

The certificate is reproduced by \texttt{verify/certificate} (an exact C++ evaluator, cross-checked against a
Python one, and a Python driver; about two minutes on one core), which writes every certified cell with its depth and
margin to \texttt{verify/faces.txt.gz}. An independent program, sharing no code with it,
checks the log: exact polygon geometry with boundary cancellation, so that the polygons tile $\mathcal R$ without
overlap; every internal edge interval and vertex covered by exactly one segment or point cell; and every margin
recomputed with its own evaluator, all equal to the logged values and all positive. It rejects deliberately corrupted
logs. There is no Lean formalisation.

The analytic Sections 2 to 5 were found by Codex (OpenAI) and checked line by line by Claude (Anthropic). The cell
certificate, its algorithm and code were written by Claude; Codex wrote the independent checker. Codex also searched
for prior work. The author takes responsibility for the content.

\end{document}